\documentclass[11pt]{article}
\usepackage[hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}

\newtheorem{theorem}{Theorem}
\newcommand{\Inv}{\mathcal{I}}
\newcommand{\Cat}{\operatorname{Cat}}

\title{A central binomial enumeration for two classes of inversion sequences}
\author{\href{https://orcid.org/0009-0006-9378-2567}{Sunidhi Ashtekar}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that, for every \(n\ge 1\), the number of length-\(n\) inversion
sequences avoiding \(101,102,110\) is \(\binom{2n-2}{n-1}\). This agrees
with the count for the avoidance class of \(021,100,101\) and proves
Conjecture~2(1) of Callan, Jel\'inek, and Mansour. For the first class we
encode legal extensions by the gaps between values already seen and
solve the resulting generating-function equations by a kernel substitution.
A second enumeration of the \(021,100,101\) class uses the position of
the optional zero after the first positive entry. Both enumerations and
their equality are formalized in Lean~4.
\end{abstract}

\section{The conjecture}

An inversion sequence of length \(n\) is a word \(e_0e_1\cdots e_{n-1}\)
with \(0\le e_i\le i\). A word contains a pattern \(p_1p_2p_3\) if
the entries at some three increasing positions have exactly the same strict
comparisons and equalities as \(p_1,p_2,p_3\). For a set \(P\) of patterns,
let \(\Inv_n(P)\) be the inversion sequences that avoid every member of \(P\).

Callan, Jel\'inek, and Mansour \cite{cjm} left two comparisons unresolved
in their classification of triples of length-three patterns. The first,
Class~110, asks whether
\(\lvert\Inv_n(101,102,110)\rvert=\lvert\Inv_n(021,100,101)\rvert\)
for every \(n\). Callan and Mansour previously enumerated the second
class \cite{cm}. We give proofs of the counts on both sides.

\begin{theorem}
For every \(n\ge1\),
\[
\lvert\Inv_n(101,102,110)\rvert
=\lvert\Inv_n(021,100,101)\rvert
=\binom{2n-2}{n-1}.
\]
At \(n=0\) each class contains the empty word.
\end{theorem}

\section{The class avoiding \(101,102,110\)}

\subsection{The extension rules}

An earlier equal pair \(a,a\) requires the next value to be at least \(a\),
by avoidance of \(110\). An earlier descending pair \(a,b\) requires it
to be strictly below \(a\), by avoidance of \(101\) and \(102\). Every
forbidden triple involving the next value is covered by one of these
conditions, so the legal choices form an interval after imposing the
position bound. Its lower endpoint is the largest value of any earlier
equal pair, or \(0\) if there is no such pair. After the compulsory
initial \(0\) this endpoint has always been seen.

Partition the interval into gaps, beginning a gap at every seen value.
Each gap consists of one seen value followed by some unused values.
The state is \emph{bounded} if an earlier descending pair has imposed a
strict upper bound. Otherwise it is \emph{growing}, so the position bound
can extend the interval by one on the next move.

Suppose the next value \(x\) lies in a gap of width \(g\).
The first seen value larger than \(x\), if present in the interval, gives
the new strict upper bound. This discards all later gaps. Any already
seen value outside the interval is irrelevant to this update: a value
below the interval cannot exceed \(x\), and a value above it cannot
improve the existing upper bound. If \(x\) is the first value of its gap,
the new equal pair raises the lower endpoint to \(x\), discarding all
earlier gaps. Otherwise, writing \(d\) for the distance from the first
value to \(x\), the earlier gaps survive and the chosen gap splits into
gaps of widths \(d\) and \(g-d\). Here \(1\le d<g\).

The only moves that leave a growing state growing are choices in its
last gap. In these moves one additional unused value is included at the
right. Thus the ordered gap widths and the bounded or growing status
determine all continuation counts.

\subsection{Continuation series}

Use \(z\) to mark continuation length. Let \(f(\alpha)\) be the
continuation series for a bounded list of gaps \(\alpha\), and let
\(u(\alpha,g)\) be the growing series with last gap \(g\) and earlier gaps
\(\alpha\). Write \(u_g=u(\varnothing,g)\) and \(f(\varnothing)=1\).
The part \(f(\alpha)\) counts the empty continuation and all choices
in gaps strictly before \(g\). The extension rules give
\begin{align}
 f(\alpha,g)&=f(\alpha)+z f(g)
    +z\sum_{d=1}^{g-1}f(\alpha,d,g-d),\label{eq:f}\\
 u(\alpha,g)&=f(\alpha)+z u_{g+1}
    +z\sum_{d=1}^{g-1}u(\alpha,d,g-d+1).\label{eq:u}
\end{align}
These recurrences determine the continuation series by coefficient
induction on the number of moves.

Define \(A_g,B_g,C_g,D_g\) for \(g\ge1\) by
\begin{align*}
A_g&=1+z\sum_{d=1}^{g-1}A_dA_{g-d},\\
B_g&=z(A_g+B_g)+z\sum_{d=1}^{g-1}(A_{g-d} B_d+B_{g-d}),\\
C_g&=1+z\sum_{d=1}^{g-1}C_{g-d+1} A_d,\\
D_g&=z(C_{g+1}+D_{g+1})
    +z\sum_{d=1}^{g-1}(C_{g-d+1} B_d+D_{g-d+1}).
\end{align*}
These equations define the coefficients simultaneously starting with
degree zero, since each recursive term is multiplied by \(z\).
The formulas
\[
 f(\alpha,g)=A_g f(\alpha)+B_g,\qquad
 u(\alpha,g)=C_g f(\alpha)+D_g
\]
follow by inserting the affine expressions in \eqref{eq:f}
and \eqref{eq:u}. In particular, applying two successive bounded
extensions gives
\(f(\alpha,d,h)=A_h A_d f(\alpha)+A_h B_d+B_h\).
Applying a growing extension after a bounded one gives
\(u(\alpha,d,h)=C_h A_d f(\alpha)+C_h B_d+D_h\).
These identities yield the four coefficient equations above, and
uniqueness of \eqref{eq:f} and \eqref{eq:u} identifies the constructed series.

Immediately after the initial \(0\), the interval consists of the values
\(0,1\), giving a growing single gap of width two. Since \(C_1=1\),
we have \(D_1=z(C_2+D_2)=zu_2\). The enumerating series including the
empty word is therefore \(1+D_1\).

\subsection{Kernel substitution}

Write \(A=\sum_{g\ge1}A_g t^{g-1}\), with analogous notation
for \(B,C,D\). The equations become
\begin{align*}
A&=(1-t)^{-1}+zt A^2,\\
B&= z A+z(1-t)^{-1}B+zt A B,\\
C&=(1-t)^{-1}+z(C-1)A,\\
D&=z(C+D-1-D_1)/t+z(C-1)B+z(D-D_1)/(1-t).
\end{align*}
The quotient by \(t\) is defined because its numerator has zero constant
coefficient in \(t\). Let \(T\) be the series with \(T(0)=0\) and
\(T(1-T)=z\). Multiplying the last equation by \(t(1-t)\) and substituting
\(t=T\) cancels \(D\). Substitution is well defined because \(T\) has
positive order. After cancellation of \(z\), the result is
\[
D_1=(C-1)(1-T+zB),
\]
where \(B,C\) now denote their evaluations at \(T\). Put \(Y=(1-T)A\)
with \(A\) evaluated at \(T\). The other three equations give
\[
Y=1+T^2Y^2,\qquad
B=\frac{TY}{1-T-T^2Y},\qquad
C-1=\frac{T}{(1-T)(1-TY)}.
\]
It follows that
\[
D_1=\frac{z}{(1-TY)(1-T-T^2Y)}
   =\frac{z}{1-2T}.
\]
Indeed the denominator product is \(1-T-TY+T^3Y^2=1-2T\).
All denominators inverted have constant coefficient one.

The identity \(T(1-T)=z\) implies \(T'=(1-2T)^{-1}\).
Writing \(T=zK\), we have \(K=1+zK^2\), so \(K\) is the Catalan
series. Thus for \(n\ge1\) the coefficient of \(z^n\) in \(D_1=zT'\)
is \(n\,\Cat_{n-1}=\binom{2n-2}{n-1}\).

\section{The class avoiding \(021,100,101\)}

The initial zero means that avoidance of \(021\) forces all positive
entries to be weakly increasing. Avoidance of \(100\) then allows at
most one zero after the first positive value, and \(101\) requires that
the positive entries on opposite sides of this zero be strictly separated.
These three conditions also suffice. An occurrence of \(021\) would
give a descending pair of positive values. An occurrence of \(100\)
would have two smaller equal values after a positive entry, so both
would have to be zero. In \(101\), the middle value would have to be
zero and the two equal positive values would violate strict separation.

Once the first positive value has been placed, let \(g\) denote the
number of legal positive choices for the next entry. The positive
choices are consecutive. If they are read from largest to smallest,
they lead to states indexed by \(2,\ldots,g+1\). This rule holds whether
or not the late zero is available. Choosing the zero, if available,
increments both the lower positive bound and the position bound,
keeping \(g\) fixed and disabling any further late zero.

Let \(P_g\) be the continuation series with the late zero unavailable,
and \(Q_g\) the series with the zero still available. The first satisfies
\[
 P_g=1+z\sum_{j=2}^{g+1}P_j.
\]
The unique solution is \(P_g=K^g\), by summing the geometric progression
and using \(K-1=zK^2\). For each continuation of \(k\) positive moves,
the optional zero can be inserted in any of its \(k+1\) gaps. Inserting
it leaves the index \(g\) at that step unchanged, so this operation is
bijective on the labeled choices with the insertion place recorded.
Consequently \(Q_g=P_g+z(zP_g)'\).

Let \(R_m\) be the continuation series after \(m\ge1\) zeros and no
positives. Appending zero moves to \(R_{m+1}\). The first positive
choice leads to one state of each index \(2,\ldots,m+1\), giving
\[
R_m=1+zR_{m+1}+z\sum_{j=2}^{m+1}Q_j
    =K^m+z^2(K^m)'+zR_{m+1}.
\]
The second equality follows by differentiating
\(z\sum_{j=2}^{m+1}P_j=K^m-1\).
Substitution and \(K-1=z K^2\) give the solution
\[
 R_m=K^{m+1}+z^2 K'\bigl(mK^m+zK^{m+2}\bigr).
\]
To check this, subtract \(zR_{m+1}\) from the displayed expression
and collect the terms involving \(K'\). The difference is
\(K^m+z^2mK^{m-1}K'\). Coefficient induction gives uniqueness.

At \(m=1\), \(K+zK^3=K^2\), so \(R_1=K^2+z^2K'K^2\).
Differentiating \((1-T)K=1\) yields \((1-2T)K'=K^2\).
Therefore
\[
 (1-2T)R_1=(1-2T)K^2+z^2K^4=(1-T)^2K^2=1.
\]
The complete series is \(1+zR_1=1+z/(1-2T)\), as required.

\section*{Formal verification and provenance}

The Lean project uses finite inversion sequences with entry \(i\) in
\(\mathrm{Fin}(i+1)\) and quantifies over every triple of increasing
indices. The finite words of both labeled trees are shown to enumerate
the respective avoidance classes without duplicates. The formal series
calculations use rational power series. The concluding declaration
\texttt{Class110.class110} proves a bijection exists for every length.
The main theorem and both counting theorems depend only on
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
The sources and replay instructions are in
\href{https://github.com/sunidhiashtekar/discoveries/tree/d6446316f6448b140ea01d1e85bc849346aa19fc}
{the Discoveries repository}.

OpenAI Codex developed the enumeration arguments and Lean formalization
and drafted this manuscript under Sunidhi Ashtekar's research direction.
The manuscript is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}